\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=22mm]{geometry}
\usepackage{amsmath,amssymb}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue]{hyperref}

\newcommand{\file}[1]{\path{#1}}
\newcommand{\lean}{\textsc{Lean}~4}
\newcommand{\status}[1]{\textbf{[#1]}}
\newcommand{\RA}{\raggedright\arraybackslash}
\newcommand{\Rleanver}{4.33.1}
\newcommand{\Rquantver}{4.35.0}
\title{Adversarial Multi-AI and Independent-Kernel Verification in Frontier Mathematics:\\
An Empirical Study of 31 Numbered Defect Groups Across Four Projects}

\author{Robert Kadlec\thanks{Masaryk University, Brno, Czech Republic. Email: \texttt{kadlecr@mail.muni.cz}. ORCID: \href{https://orcid.org/0009-0003-9245-8130}{0009-0003-9245-8130}. Purely AI-generated research directed and supervised by the author, by whom full scholarly responsibility for the integrity, accuracy, and publication of all reported results is assumed (all mathematical derivations, Lean~4 formalizations, verification scripts, audits, and manuscript prose were executed by AI systems). This paper forms part of a broader research project investigating the respective competencies of humans and large language models.}\\[3pt]
\small Single human author directing a multi-AI campaign across\\
\small Antigravity/Gemini, OpenAI Codex, Anthropic Claude, and \lean{} checkers}
\date{November 28, 2026}

\begin{document}
\maketitle

\begin{abstract}
Large-language-model agents now generate thousands of lines of \lean{} code, high-precision numerical certificates, and research manuscripts at a pace where trust---not generation---is the primary bottleneck. We report an empirical study of a multi-agent mathematical research campaign directed by a single human author (Robert Kadlec) across four projects: formal quantum-circuit lower bounds and synthesis (P1), structural auditing of a million-declaration Riemann Hypothesis archive and post-RH frontier (P2), irrationality exponents of CM abelian periods via separated weights (P3), and arithmetic genus and monodromy of a simultaneous-reality curve (P4). Across Waves~1--3C, a post-T5 genus push, and clean-machine Linux~\texttt{x86\_64} QA, our adversarial pipeline catalogued 31 numbered confirmed defect groups---spanning \texttt{def}/\texttt{abbrev} reducibility mismatches, wrapped-line axiom-parser omissions, sign and branch-coverage bugs in arithmetic-geometry certificates, self-invalidating hash pins, misattributed literature, and Linux linker/\texttt{tmpfs} RSS accounting defects. Cross-tabulating all 31 groups against their primary detecting layers demonstrates sharp complementarity: clean-host Linux gates caught 3 high-severity build, portability, and measurement defects that escaped LLM readers, whereas cross-model AI referees caught 22 groups of mathematical, specification, provenance, and second-order patch regressions outside the kernel's boundary (a share conditional on audit frequency in this single-project case study). We accompany this taxonomy with four open verification tools---highlighted by \file{KroneckerFpCertV2} and \file{lean-slice-oss}, whose cross-OS theorem-unfold ablation establishes that disabling theorem unfolding breaks Mathlib checking on \texttt{Rat.instEncodable}---seven operational protocols, and a post-v3 release-bundle audit case note motivating an end-to-end packaging gate.
\end{abstract}

\section{Introduction}\label{sec:intro}

AI-assisted mathematical workflows now routinely combine computer algebra, arbitrary-precision interval arithmetic, and large-scale formalization in \lean{}~\cite{lean4} over Mathlib~\cite{mathlib}. Experience across recent formalization campaigns shows that two opposite failure modes dominate: an unrefereed single agent frequently overstates its findings or misquotes external work, while even a kernel-checked \lean{} theorem certifies only the exact formal statement inside the kernel---which can quietly drift away from the theorem advertised in prose~\cite{buzzard2024}.

This paper reports an empirical post-mortem (Version~3, updated through November~28, 2026) of a multi-project research campaign directed by a single human author (Robert Kadlec, Masaryk University, Brno) orchestrating purely AI-executed research under an adversarial triangulation protocol across three distinct model families (Google Gemini/Antigravity, OpenAI Codex, and Anthropic Claude), a five-check \lean{} verification pipeline, clean-machine Linux~\texttt{x86\_64} replays, and human editorial oversight. Building on the initial 21-group catalog (Waves~1--3B), we catalog \emph{31 numbered confirmed defect groups} across Projects~P1--P4, Tracks~T1--T7, the post-T5 Paper~4 genus push, and clean-machine Linux QA of \file{lean-slice-oss}, map each group to its primary detecting layer under an explicit mechanistic-trigger rule, document four open verification tools, and record post-v3 pre-submission release-bundle audit findings that motivate a dedicated final packaging gate.

\paragraph{Contributions.}
\begin{enumerate}
\item \textbf{Honest multi-checker architecture (Section~\ref{sec:arch}):} an explicit accounting of what a five-check \lean{} pipeline actually guarantees, separating distinct codebases from shared kernels and introducing a three-tier epistemic taxonomy (Tiers~A, B, C) plus four claim-status tags (\status{verified}, \status{conditional}, \status{simulated}, \status{absent}).
\item \textbf{Empirical catalog of 31 numbered defect groups (Section~\ref{sec:catalog}):} grouped confirmed defects across Projects~P1--P4, Campaign Waves~1--3C (Tracks~T1--T7), the post-T5 Paper~4 genus push, and clean-machine Linux~\texttt{x86\_64} QA of \file{lean-slice-oss}, classified by severity, defect type, and repair status.
\item \textbf{Detection-layer matrix (Section~\ref{sec:matrix}):} a quantitative cross-tabulation across all 31 groups showing how formal kernels, clean-host Linux gates, cross-model AI referees, blind/external reviews, and human oversight covered complementary error classes, together with the explicit primary-detection-layer attribution rule.
\item \textbf{Four open verification tools with Windows and Linux~\texttt{x86\_64} benchmarks (Section~\ref{sec:tools}):} \file{KroneckerFpCertV2}, \file{lean_dag_audit}, \file{stream_export_audit}/\file{lean-export-stream}, and \file{lean-slice-oss} (\file{SliceFrontendV2_OSS} plus \file{nanoda_lib} file-backed arena patches and the \texttt{Rat.instEncodable} causal theorem-unfold ablation).
\item \textbf{Actionable protocols and post-v3 release-bundle audit (Sections~\ref{sec:lessons}--\ref{sec:conclusions}):} seven concrete engineering rules derived directly from the 31 observed failure groups, supplemented by post-v3 pre-submission release-bundle audit findings and explicit conclusions.
\end{enumerate}

\section{Adversarial Multi-AI and Multi-Checker Architecture}\label{sec:arch}

\subsection{Role Separation, Read-Only Boundaries, and Epistemic Tiers}\label{ssec:roles}

The campaign operated over four frontier projects:
\begin{itemize}
\item \textbf{P1 (Quantum algorithms, \lean{}~\Rquantver{}):} adaptive \texttt{GroverFindAny} lower bounds, unconditional \texttt{GroverFindAll} lower bounds (Track~T2: fiber Theorem~A and Belovs--Yolcu Johnson adversary Theorem~B proving $r \ge 1/(16\pi) \approx 0.01989436$, capping speedup over \texttt{GR0} at $\le 3.4973\times$, alongside parametric frozen-spec bridge \texttt{T2-m1}), \texttt{ArcsinK25} circuit synthesis ($366{,}200$ $T\times Q$ vs.\ $369{,}800$), and fault-tolerant lattice-surgery resource estimates.
\item \textbf{P2 (Riemann Hypothesis archive audit and post-RH frontier, \lean{}~\Rleanver{}):} dependency-graph auditing, zero-commit compilation (\file{lean-slice-oss}), sub-polynomial Landau-window obstructions (\file{SubPolySuperoscSeries.lean}) around a $1.265$-million-declaration RH archive, and post-RH non-abelian $S_3$ Hecke and Rankin--Selberg obstructions (Track~T6).
\item \textbf{P3 (CM abelian periods and Beta values, \lean{}~\Rleanver{}):} separated-weights $\mu(\omega) = 2$ conditional formalization, full integral-closure multivariate Hensel Lemma~2.9 (\file{MultivarHenselFullLemma29.lean}), fixed-chart genus-2 Beta period bridges (\file{Genus2FixedChartBridge.lean}), eigenclass non-annihilation (\file{EigenclassNonAnnihilation.lean}), and level-$8,12$ algebraic twist irreducibility certificates.
\item \textbf{P4 (Simultaneous-reality curve, \lean{}~\Rleanver{}):} arithmetic genus enclosure tightened from $6{,}631 \le g(C) \le 16{,}570$ through P4-06 ($12{,}909$), Track~T5 ($9{,}037$, $+3{,}872$ units), and the audited post-T5 push to $6{,}631 \le g(C) \le 7{,}423$ ($302{,}117/302{,}909$ units certified under Global Inputs~(G1)--(G3)), full monodromy $S_{269}$, and gonality $d \ge 26$ for twin-factor deformations of Salikhov's $\pi$-integral~\cite{salikhov,zz}.
\end{itemize}

Three operational invariants governed every audit wave: (1)~\emph{disjoint authorship and review}---no model family audited code or prose it had written (Gemini-authored artifacts were audited by OpenAI Codex or Anthropic Claude, and vice versa); (2)~\emph{strict read-only upstream directories}---frozen releases were hashed before and after every audit; and (3)~\emph{explicit epistemic tiering}: \textbf{Tier~A} denotes machine-checked \lean{} theorems with zero \texttt{sorry}/\texttt{native\_decide} and standard axioms only; \textbf{Tier~B} denotes deterministic, clean-machine reproducible Python/FLINT/SymPy computations with pinned digests; and \textbf{Tier~C} denotes unrefereed human or AI-assisted mathematical prose.

\subsection{The Five-Check \lean{} Pipeline and Its True Independence}\label{ssec:pipeline}

Every Tier~A module was processed through five sequential checker invocations wrapped by a single-threaded mutex driver (\file{run_lean_locked.py}, \texttt{LEAN\_NUM\_THREADS=1}, \texttt{RAYON\_NUM\_THREADS=1}) recording source, object, and export SHA-256 digests: (1)~\texttt{lean} (\Rleanver{} or \Rquantver{}, printing \texttt{\#print axioms} for every target), (2)~\texttt{leanchecker} (replaying compiled \texttt{.olean} terms), and (3--5)~export via \texttt{lean4export~3.1.0} followed by three external export checkers: \texttt{con-leche --verified}, \texttt{con-ron --verified}, and \texttt{nanoda\_bin}~\cite{nanoda}.

Table~\ref{tab:checkers} states the real independence boundaries read directly from the campaign receipts. Crucially, ``five checks'' spans at most \emph{four} codebases: \texttt{lean} and \texttt{leanchecker} share the official C++ Lean kernel, \texttt{con-leche} and \texttt{con-ron} share an export-checking specification, and on unpatched \lean{}~\Rleanver{} exports \texttt{nanoda\_bin} emits zero typechecker errors alongside a benign pretty-printer diagnostic (\texttt{Unable to print axioms}, Finding~\texttt{W2-1}---subsequently fixed in Patch~2 of \file{lean-slice-oss} with exact tagged \texttt{Name} component reporting) while enforcing its strict three-axiom permit list (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}) via \texttt{unpermitted\_axiom\_hard\_error: true}. Calling this pipeline ``five independent kernels'' is therefore inaccurate; accurate phrasing is ``five checks across four checker codebases.''

\begin{table}[t]
\centering
\caption{Five checker invocations and their actual trust boundaries across campaign receipts.}\label{tab:checkers}
\small
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}>{\RA}p{2.9cm}>{\RA}p{3.0cm}>{\RA}p{9.2cm}@{}}
\toprule
Invocation & Codebase & Actual guarantee and observed caveat \\
\midrule
\texttt{lean} & Official kernel (\Rleanver{} / \Rquantver{}) & Elaborator plus kernel; primary source of per-target \texttt{\#print axioms} output (subject to line wrapping on long declaration names, Defect~\#21). \\
\texttt{leanchecker} & Same official kernel & Independent invocation replaying \texttt{.olean} environment; not an independent kernel implementation. \\
\texttt{con-leche}, \texttt{con-ron} (\texttt{--verified}) & External v4.36.0 & Check \texttt{lean4export~3.1.0} stream; decline (exit~2) reflexive mutual inductives and exhaust fuel (exit~3) on monolithic $>200$~MB exports. \\
\texttt{nanoda\_bin} & External Rust v4.36.0 / \texttt{0.4.32} & Independent typechecker; enforces 3-axiom hard-error permit list; unpatched \Rleanver{} runs emit benign \texttt{Unable to print axioms} (repaired in \file{lean-slice-oss} Patch~2; \Rquantver{} prints axioms cleanly). \\
\bottomrule
\end{tabular}
\end{table}

\section{Empirical Catalog of 31 Numbered Defect Groups}\label{sec:catalog}

Tables~\ref{tab:defects1}, \ref{tab:defects2}, and~\ref{tab:defects3} record all 31 numbered confirmed defect groups caught across Projects~P1--P4, O-03, Tracks~T1--T7 (Waves~1--3C), the post-T5 Paper~4 genus push, and clean-machine Linux~\texttt{x86\_64} QA of \file{lean-slice-oss}. Several numbered entries bundle closely related sub-issues (e.g.\ \#5, \#14, \#16, \#26, \#30, \#31) and are assigned to a single primary detecting layer and primary defect class in Table~\ref{tab:matrix}; additional notes outside the 31 numbered rows (including earlier P4-06 edge cases, \file{reports/O-08.md}, and Finding~B1) are summarized below. Every entry corresponds to an archived audit report, diff, or receipt on disk (Appendix~\ref{app:receipts}).

\begin{table}[t]
\centering
\caption{Confirmed defect groups \#1--\#11 (Projects P1, P2, and P3 early waves). Severity: Crit.\ = Critical, High, Med.\ = Medium, Low.}\label{tab:defects1}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}r>{\RA}p{1.05cm}>{\RA}p{5.9cm}>{\RA}p{3.5cm}>{\RA}p{0.9cm}>{\RA}p{2.7cm}@{}}
\toprule
\# & Proj. & Defect / Vulnerability & Caught By & Sev. & Status \\
\midrule
1 & P1 & \texttt{def} instead of \texttt{abbrev} on \texttt{weakChosenBatch} caused \texttt{ReducibilityHints} mismatch & Upstream Linux \texttt{lake comparator} & High & Fixed (\texttt{v1.0.1}) \\
2 & P1 & Equivalence of \texttt{Feasible} with \file{Grover.lean} spec claimed by ``direct inspection'' only & Blind cross-model AI PDF review & High & Fixed via \texttt{rfl} theorem (\texttt{P1-01}) \\
3 & P1 & \texttt{Track1THC} prose claimed CAR missing upstream; actually present on branch \texttt{discoveries} & Codex cross-audit (\texttt{P1-06}) & Med. & Scoped in App.~B fix \\
4 & P1 & Initial FT resource table double-counted \texttt{CZ} as $2\cdot\text{CNOT}$ and lacked separate parser receipt & Claude Opus Wave~1 (\texttt{C1,C3,C4}) & Med. & Fixed and reproduced (\texttt{P1-08}) \\
5 & P2 & 7 portability bugs in Linux replay scripts (\texttt{elan}, \texttt{nanoda} pin, 7 missing \texttt{.olean} hashes, 18 targets lacking \texttt{\#print axioms}) & Clean-Linux run by human colleague & High & Fixed (\texttt{v2.1.0-pre}, 24/24 match) \\
6 & P2 & Thread mix-up placed two P2 versions into release folder and omitted P4 manuscript & Human author + session audit & High & Fixed and verified \\
7 & P2 & Unnoticed concurrent literature (Nov~25: \file{lsernau/grh-lean} $154\times$ compression; \file{riemann-rev} overlap on Thm.~6.1) & Blind cross-model review + web scan & High & Documented (\texttt{P2-03/04}) \\
8 & P2 & \texttt{UnusedSlot80/33} were not dead namespaces; \texttt{HypothesesH.deg} live; \texttt{PUnit.\{2\}} dummy in \texttt{CertificateGrounding} & Codex + Claude Sonnet audit & High & Fixed (\texttt{v2.0.0}) \\
9 & P3 & Misattributed external work~\cite{chudnovsky2026} as ``conditional formalization'', whereas its 976 \lean{} files prove $\mu(\Omega)=2$ unconditionally & Reviewer + direct audit (\texttt{P3-01}) & Crit. & Patched (with fix \#10) \\
10 & P3 & Patch \file{p3_01_scope.patch} hunk~2 left dangling pronoun ``it'', misattributing P3's own engine to external paper & Claude Opus Wave~1 (\texttt{A1}) & Med. & Fixed in \texttt{p3\_rebased} \\
11 & P3 & Obstruction~(1) heading wrote ``($g \ge 2$)'' while range $2 \le \dim Y \le g-1$ is empty at $g=2$ & Reviewer (\texttt{P3-08}) & Low & Fixed in diff \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[t]
\centering
\caption{Confirmed defect groups \#12--\#21 (Projects P3, P4, O-03, and Waves~1--3B).}\label{tab:defects2}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}r>{\RA}p{1.05cm}>{\RA}p{5.9cm}>{\RA}p{3.5cm}>{\RA}p{0.9cm}>{\RA}p{2.7cm}@{}}
\toprule
\# & Proj. & Defect / Vulnerability & Caught By & Sev. & Status \\
\midrule
12 & P3 & \file{MultivarHenselLemma29.lean} proved normalized rational core, not full $\mathcal{O}_{\mathbb{L}}$ denominator or truncated primitive $G_i$ of Lemma~2.9 & Codex Wave~1 audit (\textbf{FAIL} for full L2.9) & High & Closed in T3 (\file{MultivarHenselFullLemma29}) \\
13 & P3 & \file{Genus2BetaPeriodIdentity.lean}: sign discrepancy on $C_5^+$ ($1-4x^5$ vs.\ $4x^5+1$); single-sheet ray on $C_5^-$ missing oval factor~2 & Codex Wave~1 audit & Med. & Explicit ray/oval labeling \\
14 & P3 & Divergent Flint--Hills example ($a=b=2$, later $a=b=3$) in prose; $\sqrt{2}$ error in unflagged $B(3/8,3/8)$ certificate script & External + Codex/Claude recomputation & High & Fixed in \texttt{v2.2.0} \\
15 & P4 & Special-fiber branch filter mistaken for arithmetic integrality over $\mathbb{Z}_{(p)}$ + hardcoded \texttt{holdout\_verified = True} flag & Codex + ChatGPT~6~Pro pre-\texttt{v1.0.0} & Crit. & Honest enclosure + P4-06/T5 proofs \\
16 & P4 & Unused \texttt{conic\_*} lemmas in \file{DVRConductorNoGoingUp}; overblown abstract; missing OpenAI $\mu(\pi)=2$ citation and companions & Blind cross-model review (\texttt{P4-01/02/03}) & High & Fixed in master upgrade \\
17 & P4 & Lemma~3.2 general-$p$ remark omitted primes $17$ and $41$ dividing leading coefficients $-272, -164$ (not the resultants) & Claude Opus Wave~2 (\texttt{P-C3}) & Med. & Added $\{2,3,5,11,17,41\}$ \\
18 & P4 & \file{LocalClusterLemmas.lean} omitted $\mathbb{Q}(C)$-descent and $\vartheta / (R-25)\vartheta_{25}$ integrality while report called Lemma~3.3 ``complete'' & Claude Opus Wave~2 (\texttt{P-C1,P-C2}) & Med. & Tier~A table narrowed \\
19 & O-03 & Benchmark files \file{BenchB350.*} deleted mid-audit; standalone \file{KroneckerFpCert} lacked a concrete end-to-end instance & Claude Opus Wave~2 (\texttt{K1}) & Med. & Closed in T4 (\file{KroneckerFpCertV2}) \\
20 & P3/P4 & Per-target \texttt{\#print axioms} stdout transcripts not archived in JSON receipts for \texttt{P3-04(a,b)} & Codex Wave~1 audit & Low & Archived in T1 D5 \\
21 & P1 & Single-line regex parser in \file{verify_p1_lean5.py} dropped 1 of 21 targets (long name wrapped over 3 lines; raw stdout clean) & Claude Opus Wave~3B (\texttt{P1-R1}) & Med. & Multiline parser in T1 D2 \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[t]
\centering
\caption{Newly catalogued confirmed defect groups \#22--\#31 (Campaign Waves~3A--3C across T1--T7, post-T5 Paper~4 genus push, and clean-machine Linux~\texttt{x86\_64} QA of \texttt{lean-slice-oss}).}\label{tab:defects3}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}r>{\RA}p{1.45cm}>{\RA}p{5.5cm}>{\RA}p{3.5cm}>{\RA}p{0.9cm}>{\RA}p{2.7cm}@{}}
\toprule
\# & Proj. & Defect / Vulnerability & Caught By & Sev. & Status \\
\midrule
22 & P3 (T3) & Wrong integral lattice $(1-\zeta_8)^2\mathcal{O}\beta$ (index~4 vs.\ 2/8) in \S B.5; refuted general two-scale weight impossibility via $E\times E$ counterexample & Codex Wave~3A (\texttt{T3-B4,T3-B5b}) & High & Fixed ($\lambda=(1-t^4)\gamma$ cycle, 28 twists; \S B.4 retracted) \\
23 & P2/P4 (T4) & Overclaimed \file{SqrtM23ClassGroup3} as $h=3$ (proves $3\mid h$); inaccurate closure counts (57 mods); \texttt{Nat.land} $O(1)$ bit-work claim; missing license grants & Codex Wave~3A (\texttt{T4-04..06}) & Med. & Fixed in roadmap/audit; Apache-2.0 pilots added \\
24 & P4/Meta (T7) & Wrong sign $(-1)^n$ on odd $n$ in $W_3$ integral (quadrature tested only even $n$); misassigned single-branch saddle $t\approx 0.2675$ to Paper~4 curve & Codex Wave~3A (\texttt{T7-W1,W2,S1}) & Crit. & Fixed (all-$n$ proof $\mu_{\mathrm{eff}}(W_3)\le 4.9225204$; saddle retracted) \\
25 & Meta (T7) & \file{prime_spectral_oss} README claimed ``34 consecutive zeros'' (actual indices 1--33, 36); \file{O-08} misattributed two authors to \cite{chudnovsky2026}; \file{OrbitWindows} Table~1 $L=6,24$ & Codex Wave~3A (\texttt{T7-P2,M2,O2}) & Med. & Fixed across README, PDFs, and SHA-256 ledger \\
26 & P4 (T1) & \textbf{BLOCKING} \texttt{T1-B1}: hardened P4 verifier asserted pre-patch \texttt{script\_sha256} invalidated by the patch itself; strict non-\texttt{None} omitted in 2 scripts & Claude Wave~3B (\texttt{T1-B1,M3,M4}) & Crit. & Fixed (separate manifest, 7 strict files, 9 tests incl.\ 2 E2E PASS) \\
27 & P1/P4 (T1) & False ``i.e.'' claiming prime $3$ divides the 9 displayed constants (only denominators $24,6$); invalid 7th JSON key \texttt{\_draft\_comment}; stale TeX patch base & Claude Wave~3B (\texttt{T1-M2,M5,X1}) & Med. & Fixed (reworded, 6-key JSONs, 3 rebased patches) \\
28 & P1/P2 (T2/T6) & Untracked \file{Track2Grover/} semantic layer omitted from T2 receipts (\texttt{T2-M1}); \file{T6_REPORT} wrote in present tense about unelaborated 4.35$\leftrightarrow$4.33 application & Claude Wave~3B (\texttt{T2-M1,T6-M1}) & Med. & Fixed (157-file \file{dependency_sha256}; T6 scoped; parametric \texttt{T2-m1} bridge) \\
29 & P4 (T5) & Only 2 of 54 finite \texttt{R2/R3} centres admit both regimes (34 R2-only, 18 R3-only); standalone \texttt{branch\_orders} can drop a $y=0$ branch on reduced nodes & Codex Wave~3C (\texttt{F16,F17,F22}) & High & Logged in \file{T5_REPORT} \S 10 (3{,}872 units intact; led to \texttt{PQ-All}) \\
30 & P4 (Push) & Wrong sign $-1/(25-z)$ vs.\ $+1/(25-z)$ in \texttt{PQ11R3}; false Case~1 deduction in \texttt{PQ13R1} ($k=-20/9$ counterexample); Hensel helper accepted duplicate branches & Codex P4-Push audit & Crit. & Proofs, coverage \& $g(C)\le 7{,}423$ verified; stricter check in \file{verify_p4_push.py} (prod.\ helper unrefactored) \\
31 & Tool (\texttt{OSS}) & 4 Linux build/runner bugs (\texttt{D1} \texttt{cp -a} index, \texttt{D2} \texttt{leanc} missing \texttt{-lleanshared}, \texttt{D3} PATH shadowing \texttt{clang}, \texttt{D4} missing \texttt{lean.h}) + \texttt{X1} unmeasured \texttt{RssShmem} ($380.4$~MiB on \texttt{tmpfs} vs.\ \texttt{RssFile} on \texttt{ext4}) & Clean-machine Linux~\texttt{x86\_64} QA (Ubuntu~26.04) & High & Fixed in \file{run_linux_tests.sh} (\texttt{D1}), \file{build.py}, \file{Makefile}, \file{bench_nanoda_ab.py}, \& docs \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Context on Additional Cross-Model Findings Outside the 31 Groups.}
Between Wave~2 and Track~T5, cross-model refereeing of P4-06 (\file{CROSS_AUDIT_CODEX_P4_06.md}) bypassed the submitted Weierstrass engine via a separate truncated-branch DVR replay across 123 places / 130 closed orbits, reproducing $3{,}661/3{,}661$ delta units under~(G1)--(G3) while catching a Ferrari-cubic prose slip, proving strict arithmetic non-integrality (branch order $-2$) at $L_\pm, b=\infty$, and flagging five defensive edge cases whose subsequent repair triggered Group~\#26. Earlier in Wave~1, Claude Opus identified an obstructive universal quantifier ($\forall v_5$, Finding~B1) in \texttt{Genus2C5AlgebraicData}, later resolved by \file{Genus2FixedChartBridge.lean} proving \texttt{exists\_transcendental\_nonvanishing\_translate} in Track~T3. Additional attribution notes are preserved in \file{reports/O-08.md}.

\section{Detection-Layer Matrix and Structural Complementarity}\label{sec:matrix}

Table~\ref{tab:matrix} aggregates all 31 numbered confirmed defect groups by primary defect class and primary detecting layer. Both the row totals ($\{11, 8, 4, 5, 3\}$) and the column totals ($\{0, 3, 22, 5, 1\}$) sum to $31$.

\paragraph{Primary-detection-layer attribution rule.}
Every numbered group is assigned to exactly one primary detecting layer according to the \emph{mechanistic trigger} that first surfaced the failure, rather than the identity of the operator who initiated the run. Under this rule, Group~\#5 (seven Linux replay portability bugs discovered during a clean-Linux run operated by a human colleague) is classified under \emph{Linux} rather than \emph{Human}, because the failures were triggered mechanistically by clean-host Linux execution (\texttt{elan} setup, tool pinning, missing \texttt{.olean} hashes, and \texttt{\#print axioms} coverage) rather than by human reading or editorial review. Similarly, multi-layer Group~\#14 is assigned to its primary recomputation layer (\emph{Cross-AI}), and the \emph{Human} column ($1/31$, Group~\#6) records only defects caught directly by human organizational oversight outside automated execution or cross-model review.

To make every interior cell uniquely reproducible from Tables~\ref{tab:defects1}--\ref{tab:defects3}, the complete cell-by-cell ID allocation is:
\begin{itemize}
\item \emph{Formal/spec drift \& overclaimed Tier~A} (11): Linux (\#1); Cross-AI (\#3, \#8, \#12, \#17, \#18, \#19, \#23, \#28); Blind/Ext.\ (\#2, \#11).
\item \emph{Math/algebra/certificate error} (8): Cross-AI (\#4, \#13, \#14, \#15, \#22, \#24, \#29, \#30).
\item \emph{Literature attribution \& concurrency} (4): Cross-AI (\#25); Blind/Ext.\ (\#7, \#9, \#16).
\item \emph{Verification script / receipt / parser bug} (5): Linux (\#5, \#31); Cross-AI (\#20, \#21, \#26).
\item \emph{Prose/patch regression \& logistics} (3): Cross-AI (\#10, \#27); Human (\#6).
\end{itemize}
Four structural observations emerge from this expanded sample.

\begin{table}[t]
\centering
\caption{Detection-layer matrix across all 31 numbered defect groups (rows: primary defect class; columns: primary detecting layer). Every row and column sum is exact.}\label{tab:matrix}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\RA}p{4.6cm}rrrrrr@{}}
\toprule
Defect Class & Kernel & Linux & Cross-AI & Blind/Ext. & Human & Total \\
\midrule
Formal/spec drift \& overclaimed Tier~A & 0 & 1 & 8 & 2 & 0 & 11 \\
Math/algebra/certificate error & 0 & 0 & 8 & 0 & 0 & 8 \\
Literature attribution \& concurrency & 0 & 0 & 1 & 3 & 0 & 4 \\
Verification script / receipt / parser bug & 0 & 2 & 3 & 0 & 0 & 5 \\
Prose/patch regression \& logistics & 0 & 0 & 2 & 0 & 1 & 3 \\
\midrule
\textbf{Total catalogued (31 groups)} & \textbf{0} & \textbf{3} & \textbf{22} & \textbf{5} & \textbf{1} & \textbf{31} \\
\bottomrule
\end{tabular}
\end{table}

\begin{enumerate}
\item \textbf{Zero of the 31 post-compilation defect groups were caught by \lean{}'s kernel alone.} This neither indicts \lean{}---whose kernel rejected countless proof errors \emph{during} authoring before artifacts entered audit---nor measures kernel recall. Rather, it reflects that residual defects surviving to post-compilation waves (statement drift, missing provenance hashes, algebra/sign errors in Tier~B certificates, broken receipt verifiers, Linux linker and RSS-accounting bugs) lie strictly outside the kernel's trust boundary.
\item \textbf{Cross-model adversarial AI auditing accounted for 22/31 groups ($71.0\%$), including all 8 math/certificate error groups and every critical regression in Waves~3A--3C.} Notably, cross-audits repeatedly caught \emph{test-blindness bugs} (Group~\#24: $W_3$ quadrature checked only even $n$, hiding a wrong $(-1)^n$ sign on odd $n$; Group~\#26: unit tests exercised standalone helpers without running the patched verifier end-to-end, hiding a self-invalidating \texttt{script\_sha256} pin; Group~\#30: a sign error in \texttt{PQ11R3} and false Case~1 deduction in \texttt{PQ13R1}) as well as \emph{second-order patch regressions} (Groups~\#10, \#14, \#27). Crucially, adversarial review also generated positive mathematical breakthroughs: repairing Groups~\#22, \#24, and~\#29 produced the explicit integral cycle $\lambda=(1-t^4)\gamma$ covering all 28 twists, an all-$n$ proof of $\mu_{\mathrm{eff}}(W_3) \le 4.9225204$, and \texttt{Theorem PQ-All}.
\item \textbf{Clean-host Linux~\texttt{x86\_64} execution gates caught 3/31 high-severity groups that escaped LLM review.} Alongside Groups~\#1 (\texttt{def}/\texttt{abbrev} reducibility mismatch) and~\#5 (7 Linux script portability bugs), Group~\#31 demonstrated that even after two full multi-AI audit waves (Codex and Claude) on \file{lean-slice-oss}, the very first live Ubuntu~26.04.1~\texttt{x86\_64} run immediately exposed four concrete POSIX build/runner bugs (\texttt{D1}--\texttt{D4}) plus a major Linux memory-accounting caveat (\texttt{X1}: an unlinked \texttt{MAP\_SHARED} arena on RAM-backed \texttt{tmpfs} \texttt{/tmp} accounts $380.4$~MiB under \texttt{RssShmem}, hiding it from \texttt{RssAnon}/\texttt{RssFile}, whereas on disk-backed \texttt{ext4} \texttt{/var/tmp} $381.2$~MiB resides cleanly in reclaimable \texttt{RssFile}).
\item \textbf{Checker diversity exposed tooling boundaries and empirical kernel-completeness constraints.} On a 26-non-blank-line Mathlib-free reproducer (\file{PrincipalizationCertRepro.lean}), \texttt{lean}, \texttt{leanchecker}, and \texttt{nanoda\_bin} accept all declarations while \texttt{con-leche}/\texttt{con-ron} v4.36.0 decline with exit~2 on a reflexive mutual inductive. Simultaneously, cross-OS theorem-unfold ablation in \file{lean-slice-oss} overturned a widely tempting streaming optimization (Section~\ref{sec:tools}).
\end{enumerate}

\section{Open Verification Tool Suite}\label{sec:tools}

To eliminate recurring failure classes documented in Sections~\ref{sec:catalog}--\ref{sec:matrix}, the campaign produced four open verification tools, summarized with Windows and Linux~\texttt{x86\_64} benchmarks in Table~\ref{tab:tools}.

\begin{table}[t]
\centering
\caption{Verification and auditing tool suite with Windows and Linux~\texttt{x86\_64} benchmarks.}\label{tab:tools}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\RA}p{2.9cm}>{\RA}p{1.6cm}>{\RA}p{4.2cm}>{\RA}p{5.9cm}@{}}
\toprule
Tool & Tier / Lang & Primary Function & Measured Benchmark \\
\midrule
\file{KroneckerFpCertV2} (\texttt{O-03/T4}) & Tier~A / \lean{} & Pure-kernel $\mathbb{F}_p[X]$ arithmetic, Brent--Kung composition, general composite-degree Rabin irreducibility (\texttt{0 native\_decide}) & 2{,}822 code lines, 17/17 targets, 0 warnings, Wave~2 5/5 PASS (22.9~s \texttt{lean}, 21{,}282 \texttt{nanoda} decls; concrete deg~6 \& 12 irreducibles); V2 engine also powers \file{GeometricMonodromyAndRigidityCert} (deg~269/267, 26/26 targets); earlier V1 engine certified \file{MonodromyS269Cert} in 43.2~s \texttt{lean}. \\
\file{lean_dag_audit} (\texttt{O-04}) & Tier~B / Python & Source-tree import DAG, Cooper--Harvey--Kennedy dominators, nested-comment forbidden-token scan & Chudnovsky~\cite{chudnovsky2026} (976 mod., 114{,}709 lines, 0 forbidden tokens, 225-mod.\ blowup subcone); \file{lsernau/grh-lean} (\file{grh-compact}: 794/794 mod., 112{,}827 lines; \file{grh}: 803/803 mod., 477{,}124 lines). \\
\file{stream_export_audit} \& \file{lean-export-stream} & Tier~B / Python + Rust & Single-pass NDJSON \texttt{lean4export~3.1.0} strict schema, back-ref, tagged-axiom auditor + \texttt{--liveness} model & Python: $6.738$~MiB Win / $6.750$~MiB Linux traced heap on $34.38$~MiB export (12/12 tampers); Rust: $88.9$--$95.9$~MiB/s Win, $64.9$--$69.9$~MiB/s Linux EPYC (32/32 tamper checks; $60.95\%$--$74.65\%$ proof-only exprs). \\
\file{lean-slice-oss} (\file{SliceFrontendV2_OSS} + \file{nanoda_lib} patches) & Tool / \lean{}, C, Rust & Portable Windows/POSIX zero-commit \texttt{.olean} mapping, native \file{LeanXRayDump}, and file-backed \texttt{mmap} \texttt{ExprStore} + \texttt{W2-1} fix & Live Linux~\texttt{x86\_64} QA (\texttt{gcc 15.2}, \texttt{clang 21.1}, 4/4 POSIX \texttt{mmap} tests, 58/58 \texttt{cargo test}); cuts \texttt{nanoda} Win pagefile commit $14.64\times$ ($1{,}020.07\to 69.70$~MiB) and Linux \texttt{RssAnon} $8.51\times$ ($526.72\to 61.86$~MiB, $381.2$~MiB reclaimable \texttt{RssFile} on \texttt{ext4}). \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Eliminating \texttt{native\_decide} via \texttt{KroneckerFpCertV2}.}
Polynomial irreducibility and factorization certificates over $\mathbb{F}_p$ ($p = 1{,}000{,}003$, degree up to $269$) previously tempted authors toward \texttt{native\_decide} (which adds \texttt{Lean.ofReduceBool} to the trusted computing base). \file{KroneckerFpCertV2} packs coefficients into a single GMP natural number at base $B = 2^{64}$, validates all $d+1$ limb bounds in a single arbitrary-width big-integer bitwise mask operation (\texttt{Nat.land}, whose bit work scales with the packed operand width rather than $O(1)$ bit work---reworded per Group~\#23), and proves Rabin's general composite-degree irreducibility criterion (\texttt{rabin\_irreducible\_general}) purely inside the kernel (\texttt{decide +kernel}), passing all five checks with zero warnings across 17 exported targets.

\paragraph{Bounded-Memory Verification and the \texttt{Rat.instEncodable} Theorem-Unfold Ablation.}
Memory pressure proved to be a first-class verification constraint on 32~GiB workstations, where stock \texttt{nanoda\_bin} commits $1{,}020.07$~MiB of Windows pagefile ($526.72$~MiB Linux \texttt{RssAnon}) on a single $445.01$~MiB export (\file{PostRHAbelianClosure.export}). Because \file{lean-export-stream --liveness} shows that $60.95\%$--$74.65\%$ of exported expressions occur exclusively inside theorem proof terms, permanent post-check deletion of theorem proof bodies appeared attractive. However, live instrumentation of \file{nanoda_lib~0.4.32} measured $94$, $258$, and $1{,}211$ kernel theorem proof-body unfolds across \file{DVRConductorNoGoingUp}, \file{KroneckerFpCert}, and \file{PostRHAbelianClosure}. A causal ablation (\texttt{NANODA\_DISABLE\_THEOREM\_UNFOLD=1}) executed identically on both Windows and Linux~\texttt{x86\_64} confirmed that blocking \texttt{Declar::Theorem} unfolding passes $92{,}386/92{,}388$ declarations across the three exports ($0/8{,}410$ failures on \file{DVR}, $0/20{,}441$ on \file{Kronecker}) but causes \emph{two hard kernel typechecker panics} (\texttt{assertion failed: self.def\_eq(u, v)} at \texttt{src/tc.rs:1036}) on real Mathlib declarations \texttt{Rat.instEncodable.\_proof\_3} and \texttt{Rat.instEncodable} inside \file{PostRHAbelianClosure.export} ($473$ blocked attempts). Permanent deletion of theorem bodies is therefore \emph{incomplete} for Mathlib exports. Instead, \file{lean-slice-oss}'s 3-patch series backs \texttt{ExprStore} with an immediately-unlinked file-backed \texttt{mmap} arena (\texttt{disk\_arena\_dir}), preserving exact kernel semantics across $58/58$ unit tests and $6/6$ byte-identical cross-OS checker summaries while cutting Windows pagefile commit $4.16\times$--$14.64\times$ and Linux \texttt{RssAnon} $4.10\times$--$8.51\times$. Notably, Linux run~\texttt{X1} measured the same $8.51\times$ \texttt{RssAnon} reduction and $443.2$~MiB \texttt{VmHWM} on both \texttt{tmpfs} (\texttt{/tmp}) and \texttt{ext4} (\texttt{/var/tmp}); placing \texttt{disk\_arena\_dir} on a disk-backed filesystem (\texttt{ext4}/\texttt{XFS}, avoiding \texttt{tmpfs} and NFS; Group~\#31) is specifically what shifts the $\sim 381$~MiB arena from non-reclaimable \texttt{RssShmem} ($380.4$~MiB on \texttt{tmpfs}) into kernel-reclaimable \texttt{RssFile} page cache ($381.2$~MiB on \texttt{ext4}).

\section{Protocols and Recommendations}\label{sec:lessons}

Seven operational rules directly address the 31 observed failure groups:
\begin{enumerate}
\item \textbf{Tag every claim with an epistemic tier, status, and pinned provenance.} Separate Tier~A (kernel-checked), Tier~B (deterministic script), and Tier~C (unrefereed prose) explicitly; hash-pin transitive untracked dependency layers and exclude self-invalidating script hashes from result manifests (Groups~\#26, \#28).
\item \textbf{Enforce cross-model adversarial review on every artifact \emph{and every fix}.} Treat every patch as a fresh unverified artifact (Groups~\#10, \#14, \#27). Require referees to recompute certificates using a \emph{distinct algorithm} and cover both parity regimes (Groups~\#24, \#29, \#30).
\item \textbf{Inspect cited preprints and upstream licenses at source level.} Never summarize an external formalization or assume license inheritance across distinct archives (Groups~\#9, \#23, \#25); audit actual target signatures, axiom logs, and \file{LICENSE}/\file{NOTICE} files.
\item \textbf{Require self-asserting scripts, end-to-end patch tests, and multiline receipt parsers.} Every numerical generator must assert its own residual and stationarity conditions (Groups~\#14, \#30), patch test suites must execute the patched CLI end-to-end (Group~\#26), and axiom parsers must handle wrapped multiline \texttt{\#print axioms} output with exact target-count checks (Group~\#21).
\item \textbf{Report checker codebase independence and completeness evidence honestly.} Distinguish checker invocations from distinct implementations, keep checker declines (exit~2/3) distinct from soundness rejections, and test proposed kernel optimizations by causal ablation (as with \texttt{Rat.instEncodable}).
\item \textbf{Run clean-host Linux~\texttt{x86\_64} QA before freezing releases.} A clean-machine Linux run catches \texttt{def}/\texttt{abbrev} mismatches, linker flags, \texttt{PATH}-shadowed compilers, missing headers, and \texttt{tmpfs} \texttt{RssShmem} accounting traps (Groups~\#1, \#5, \#31).
\item \textbf{Schedule memory-intensive verification sequentially with explicit RAM budgets.} Always enforce single-threaded FLINT/Lean execution (\texttt{flint.ctx.threads = 1}, \texttt{LEAN\_NUM\_THREADS=1}, \texttt{RAYON\_NUM\_THREADS=1}) behind a mutex wrapper on 32~GiB workstations and archive full stdout/stderr logs with SHA-256 manifests.
\end{enumerate}

\subsection{Post-v3 Pre-Submission Release-Bundle Audit}\label{ssec:postv3}

To preserve the frozen campaign audit boundary, Table~\ref{tab:matrix}'s 31-group matrix is left unaltered. This final pre-submission release-bundle audit was executed by an additional AI review layer (Anthropic Claude in an interactive chat session directed by the human author) rather than an external human peer reviewer. Its end-to-end review of the assembled multi-paper release bundle surfaced five concrete packaging, provenance, reporting, and prose-proof defects that slipped past per-project campaign waves:
\begin{enumerate}
\item \textbf{Missing core C source in Paper~06 (\file{lean-slice-oss}):} packaging dropped \file{c_lean/ReadonlyArchive_portable.c}, breaking the \file{Makefile} build and reducing internal \file{SHA256SUMS} integrity to $64/65$.
\item \textbf{Stale reproducer receipts in Paper~06:} all three Mathlib-free Lean reproducers (\file{ConLecheMutualRepro}, \file{ConLecheNestedRepro}, \file{PrincipalizationCertRepro}) had been edited after verification, causing their recorded \texttt{source\_sha256} digests to disagree with the packaged files.
\item \textbf{Author-metadata drift and missing AI disclosures:} companion papers exhibited an inconsistent author first name across drafts (unified to single human author Robert Kadlec), missing affiliation/ORCID headers, and omitted AI-provenance disclosures in Papers~05 and~08 and the Paper~08 cover letter.
\item \textbf{Undisclosed spurious Siegel poles in Prime Spectral Lab:} the shipped \file{README.md} omitted real-axis false positives (\texttt{spurious\_siegel\_poles\_real}) already flagged inside the JSON output, an unstated $\beta \ge 0.8$ sensitivity floor, a $100\mathrm{k}$ vs.\ $200\mathrm{k}$ parameter mismatch, and a hardcoded Windows output path.
\item \textbf{Minkowski vs.\ Hermite prime-bound proof gap in Paper~08:} invoking Minkowski's convex-body area argument yielded $\lceil (2/\sqrt{3})\sqrt{p}\rceil$ rather than the stated floor $\lfloor (2/\sqrt{3})\sqrt{p}\rfloor$, subsequently closed in two lines via Hermite's constant $\gamma_2 = 2/\sqrt{3}$.
\end{enumerate}
These five post-v3 findings provide direct empirical evidence that per-artifact verification waves do not suffice on their own: any multi-paper AI-assisted release requires a dedicated \emph{final release-bundle audit layer} that rebuilds every archive from scratch in a clean directory, checks internal manifests and receipt hashes against shipped files, executes every published script, audits cross-paper authorship and AI-disclosure uniformity, and verifies every prose proof step before deposit or submission.

\section{Conclusions and Limitations}\label{sec:conclusions}

Across 31 numbered campaign defect groups and five post-v3 release-bundle findings, the central empirical conclusion is structural complementarity: formal kernels eliminate proof-step invalidity inside formalized statements, clean-machine Linux execution catches build, portability, and memory-accounting failures invisible to text-based review, cross-model AI auditing exposes mathematical, specification-drift, and second-order patch defects outside the kernel's boundary, and a dedicated end-to-end release-bundle audit catches packaging omissions, stale receipts, and metadata drift across assembled archives. Crucially, the headline observation that cross-model AI audits caught $22/31$ ($71.0\%$) of the campaign defect groups is \emph{conditional on cross-model AI audits having been executed most frequently} in this single-project, single-author case study with no control group; it should be interpreted as realized detection share under our deployment cadence rather than an intrinsic per-run recall advantage over clean-machine testing or human review.

\paragraph{Limitations.}
This study documents one intensive research campaign directed by a single human author (Robert Kadlec) without a controlled experimental baseline; none of the underlying mathematical manuscripts has yet completed traditional human journal peer review. Our counts reflect defects discovered by our audit layers, not an unknown ground truth of all latent prose errors.

\appendix
\section{Campaign Receipt and Audit Index}\label{app:receipts}

All 31 defect groups and tool benchmarks above are grounded in archived read-only reports and JSON receipts:
\begin{itemize}
\item Master defect registry and cross-audit waves: \file{02_SLEPE_CESTY_BARIERY_A_CHYBY.md} (Version~5, 31 groups), \file{reports/O-08.md}, \file{reports/CROSS_AUDIT_CLAUDE_WAVE1.md}, \file{reports/CROSS_AUDIT_CLAUDE_WAVE2.md}, \file{reports/CROSS_AUDIT_CLAUDE_WAVE3B.md}, \file{reports/CROSS_AUDIT_CODEX_WAVE1.md}, \file{reports/CROSS_AUDIT_CODEX_WAVE3A.md}, \file{reports/CROSS_AUDIT_CODEX_P4_06.md}, \file{audits/AUDIT_CODEX_T3_T4_T7.md}, \file{audits/AUDIT_CLAUDE_T1_T2_T6.md}, \file{audits/AUDIT_CODEX_T5_DVR.md}, and \file{p4_genus_push_20261128/AUDIT_CODEX_P4_PUSH.md}.
\item Tool and cross-OS receipts: \file{wave2_verify/WAVE2_MASTER_SUMMARY.json}, \file{wave2_verify/receipts/T4_KroneckerFpCertV2_WAVE2.json}, \file{lean_slice_oss_20261128/receipts/o04_cross_archive_audit.json}, \file{lean_slice_oss_20261128/receipts/theorem_unfold_ablation_windows.json}, and \file{lean_slice_oss_20261128/receipts/linux_20261128/REPORT_EN.md} (including \file{linux_theorem_unfold_ablation.json} and \file{linux_posix_mmap_runtime.json}).
\end{itemize}

\end{document}